\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{mathptmx}}
\usepackage{microtype,xcolor,balance}
\usepackage{xurl}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Optimal qutrit entanglement transmission through a qubit and a dephased binary pointer},pdfauthor={Mark Gladden},pdfsubject={Single-use entanglement transmission with arbitrary deterministic encoding and recovery}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\vecop}{vec}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\R}{\mathcal R}
\newcommand{\N}{\mathcal N}
\newcommand{\id}{\mathrm{id}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}

\title{Optimal qutrit entanglement transmission\\through a qubit and a dephased binary pointer}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{13 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A noiseless qubit supplemented by a binary pointer can carry a qutrit perfectly when the pointer remains coherent, but not when it becomes a classical record. We determine the exact single-use entanglement-fidelity frontier, optimizing jointly over every deterministic completely positive trace-preserving encoder and recovery. A fixed balanced isometric encoder and a coherence-dependent complete recovery attain the bound. The converse permits arbitrary Kraus rank and combines a qutrit spectral-tail inequality with the requirement that both pointer sectors share one decoder; an explicit dual witness shows simultaneous saturation. For a genuinely classical pointer, we determine the exact two-label bound in all source and memory dimensions and the qutrit improvement under a budget on additional-label probability. The classical analysis uses the fixed-effect form of Farber and Gour's compression theorem. Exact physical counterexamples show why the qutrit spectral-tail step does not extend directly to logical dimension four and memory dimension three. A global weighted Cauchy certificate now shows failure even for every nuclear-norm-maximizing auxiliary array of one complete decoder, including a positive-coherence interval. Its complete polar encoder attains the fixed-decoder optimum, strictly below the balanced benchmark; the unrestricted joint optimum remains open. All attempts count, and only the declared memory and pointer cross the information cut.
\end{abstract}
\vspace{0.7em}]

\section{Introduction}
Quantum compression with an inaccessible reference asks how much of a source's entanglement can survive a smaller communication system. Classical information can help the decoder select a recovery, but the number of distinct messages matters. A coherent pointer is a different resource again: it can preserve joint amplitudes even when its own marginal state is diagonal. A useful finite-dimensional example is a qutrit communicated through a noiseless qubit and a binary pointer whose coherence is partially lost.

Hybrid quantum memories were studied by Kuperberg~\cite{kuperberg}. Arbitrary-CPTP compression through a quantum memory and a classical register also appears in measurement-preserving compression~\cite{bluhm}. Farber and Gour determine the general-source single-shot fidelity with and without free classical communication~\cite{farbergour}. Their noiseless-compression theorem implies the fixed-effect optimization used below. They also bound the outcomes of an attaining instrument while leaving its minimum classical cost undetermined~\cite[p.~13]{farbergour}. Here we fix two announced labels, or bound the probability of additional labels.

The phase-damping geometry also has direct antecedents. Bodmann, Kribs, and Paulsen study encodings into a protected factor and a phase-damped factor~\cite{bodmann}. Their generally trace-nonincreasing adjoint decoder and worst-case Hilbert--Schmidt reconstruction objective differ from optimization over complete CPTP recoveries for Bell fidelity. General finite-resource converses~\cite{tomamichel}, approximate recovery duality~\cite{beny}, recovery semidefinite programs~\cite{fletcher}, and alternating encoder--decoder optimization~\cite{reimpell} provide broader context.

Non-isometric encoding cannot be excluded in general. Near-perfect conversion results~\cite{barnum} allow a fidelity loss; Li and Jiang exhibit deterministic channels improved by higher-Kraus-rank encoders~\cite[pp.~4--5, Supplement S3.B--C]{lijiang}. Their examples are unital and covariant under $u\otimes u^*$, with physical dimension the square of the logical dimension. Here isometric sufficiency follows from a converse for this specific qutrit family, not a general restriction on encoders or a classification of all optimizers.

The main result gives the exact support function for zero-coherence and coherence-gain pairs, including noisy encoders. The classical sections resolve two-label and rare-label constraints; Section~\ref{sec:minimax} treats the separate perfect-pass reader minimax problem. Section~\ref{sec:maximizer-tail} closes the maximizer-restricted four-dimensional tail question while leaving the joint transmission optimum unresolved.

\section{Channel and fidelity conventions}\label{sec:model}
Let the logical input and output be $L=\C^3$. The physical space is $H=H_0\oplus H_1$, with $\dim H_0=\dim H_1=2$. Equivalently, $H$ consists of a qubit and a binary quantum pointer. Write $P_g$ for the sector projections and $Z=P_0-P_1$. For $0\le\nu\le1$, define
\begin{equation}\label{eq:noise}
\begin{aligned}
\N_\nu(X)&=P_0XP_0+P_1XP_1\\
&\quad+\nu(P_0XP_1+P_1XP_0)\\
&=aX+bZXZ,\quad a=\frac{1+\nu}{2},\quad b=\frac{1-\nu}{2}.
\end{aligned}
\end{equation}
Thus $\nu$ is the surviving off-diagonal-block factor, not the phase-flip probability $b$. It is also distinct from the extra-classical-label probability introduced in Section~\ref{sec:tail}.

Prepare $\ket{\Phi_D}=D^{-1/2}\sum_{i=1}^D\ket{i}_R\ket{i}_L$, set $\Phi_D=\ket{\Phi_D}\bra{\Phi_D}$, and isolate $R$. Throughout, fidelity means the unconditional Bell overlap, using the squared-fidelity convention. For qutrits,
\begin{equation}\label{eq:fidelity}
F(\E,\R;\nu)=\bra{\Phi_3}(\id_R\otimes\R\N_\nu\E)
(\Phi_3)\ket{\Phi_3}.
\end{equation}
Both $\E:L\to H$ and $\R:H\to L$ are arbitrary completely positive trace-preserving (CPTP) maps. Local ancillas and discarded environments are allowed. Every Kraus outcome and every attempt counts.

Only $H$ reaches the decoder. No encoder or noise environment returns, no additional input-dependent classical record or coherent rail crosses the cut, no entanglement is preshared, and no noise flag is supplied to the decoder. Input-independent shared classical randomness is harmless provided that the specified channel~\eqref{eq:noise} holds conditional on every seed value: apply the bounds conditionally and average. Averaging over a decoder-visible noise flag is not this assumption.

At $\nu=0$, the surviving algebra is $M_2\oplus M_2$, so the pointer is a classical binary record. At $\nu=1$, the physical space is a coherent four-dimensional system. A diagonal pointer marginal alone does not establish the former model.

\section{The unrestricted qutrit frontier}\label{sec:main}
Define $F_{\mathrm{all}}(\nu)=\max_{\E,\R\ \mathrm{CPTP}}F(\E,\R;\nu)$. Compactness of the finite-dimensional channel sets ensures attainment.
\begin{theorem}[Joint encoding and recovery]\label{thm:main}
For every $0\le\nu\le1$,
\begin{equation}\label{eq:G}
\begin{aligned}
F_{\mathrm{all}}(\nu)&=G(\nu)=\frac19\max_{0\le\theta\le\pi/4}g_\nu(\theta),\\
g_\nu(\theta)&=3+2\sqrt2(\cos\theta+\nu\sin\theta)\\
&\qquad+2\nu\sin2\theta.
\end{aligned}
\end{equation}
For $0<\nu<1$, the maximizing angle is unique and satisfies
\begin{equation}\label{eq:stationary}
\nu=\frac{\sin\theta_\nu}{\cos\theta_\nu+\sqrt2\cos2\theta_\nu}.
\end{equation}
Use $\theta_0=0$ and $\theta_1=\pi/4$. In particular,
\begin{equation}\label{eq:endpoints}
G(0)=\frac{3+2\sqrt2}{9},\qquad G(1)=1.
\end{equation}
The maximization includes encoders whose two effects $\E^*(P_g)$ have rank three.
\end{theorem}
The proof occupies Sections~\ref{sec:attain} and~\ref{sec:converse}; Figure~\ref{fig:frontier} shows the exact value. For example, at $\nu=\sqrt3-\sqrt2$ the optimizer is $\theta=\pi/6$ and $G=(4+\sqrt6)/9$.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{frontier.pdf}
\caption{Exact optimized qutrit Bell fidelity $G(\nu)$. The dashed chord joins the two optimal endpoints and is a valid but loose converse. The dotted curve is the larger of the two fixed endpoint-recovery payoffs $G(0)$ and $(5+4\nu)/9$. Optimizing the recovery improves both at every interior $\nu$. The lower dash-dot line is the separate perfect-pass Bell minimax value, not another representation of $G$.}\label{fig:frontier}
\end{figure}

\begin{corollary}[Sharp coherence-gain boundary]\label{cor:boundary}
For any fixed pair of CPTP maps put
\begin{equation}\label{eq:xy}
x=9F(\E,\R;0),\qquad y=9[F(\E,\R;1)-F(\E,\R;0)].
\end{equation}
Then $x\le3+2\sqrt2$, and on the stated interval
\begin{equation}\label{eq:boundary}
y\le\frac{x-1}{2}\sqrt{8-(x-3)^2},\qquad
5\le x\le3+2\sqrt2.
\end{equation}
Every point on this upper boundary is attained. No restriction $x\ge5$ or $y\ge0$ is imposed on arbitrary protocols. Moreover,
\begin{equation}\label{eq:expansion}
G(\nu)=\frac{3+2\sqrt2}{9}+\frac{4+3\sqrt2}{9}\nu^2+O(\nu^4).
\end{equation}
\end{corollary}
The absence of a linear term is a statement about the optimum over all deterministic encoders, not just a chosen code. Section~\ref{sec:corproof} proves the domain and endpoint qualifications in the corollary.

\section{A complete attaining protocol}\label{sec:attain}
Use sector-first physical order $(H_0,H_1)$. For $c=\cos\theta$, $s=\sin\theta$, take the encoding isometry
\begin{equation}\label{eq:W}
W=\begin{pmatrix}1&0&0\\0&1/\sqrt2&0\\0&1/\sqrt2&0\\0&0&1\end{pmatrix}
\end{equation}
and recovery Kraus operators
\begin{equation}\label{eq:B}
B_0=\begin{pmatrix}c&0&0&0\\0&1&0&0\\0&0&0&s\end{pmatrix},\qquad
B_1=\begin{pmatrix}s&0&0&0\\0&0&1&0\\0&0&0&c\end{pmatrix}.
\end{equation}
Direct multiplication gives $W^\dagger W=I_3$ and $B_0^\dagger B_0+B_1^\dagger B_1=I_4$. The recovery is complete on the entire physical space, not merely an inverse specified on the code.

For arbitrary encoder Kraus $A_\alpha$ and recovery Kraus $B_\beta$, the standard entanglement-fidelity trace identity~\cite[Eq.~(11)]{barnum} gives
\begin{equation}\label{eq:trace}
9F=a\sum_{\alpha,\beta}|\Tr B_\beta A_\alpha|^2
+b\sum_{\alpha,\beta}|\Tr B_\beta ZA_\alpha|^2.
\end{equation}
For~\eqref{eq:W}--\eqref{eq:B}, its right side becomes
\begin{equation}\label{eq:payoff}
2a(c+s+1/\sqrt2)^2+2b(c-s+1/\sqrt2)^2=g_\nu(\theta).
\end{equation}
Hence the right side of~\eqref{eq:G} is attainable. The second derivative
\begin{equation}\label{eq:concavity}
g_\nu''(\theta)=-2\sqrt2(\cos\theta+\nu\sin\theta)-8\nu\sin2\theta
\end{equation}
is strictly negative on $[0,\pi/4]$. For $0<\nu<1$, the first derivative is positive at zero and negative at $\pi/4$. Its unique zero gives~\eqref{eq:stationary}; the endpoints follow directly.

\section{Converse for arbitrary CPTP maps}\label{sec:converse}
The challenge is to bound both maps jointly, without assuming that an extreme encoder has one Kraus operator. Finite-dimensional channels admit finite Kraus representations. Write
\begin{equation}\label{eq:complete}
\sum_\alpha A_\alpha^\dagger A_\alpha=I_3,\qquad
\sum_\beta B_\beta^\dagger B_\beta=I_4.
\end{equation}
We use $\norm{\cdot}_1$ for the nuclear or trace norm, $\norm{\cdot}_F$ for the Frobenius norm, and $s_i$ for decreasing singular values.

\subsection{Dual coefficients and the encoder stack}
Suppose first $0\le\nu<1$. Frobenius duality writes the square root of~\eqref{eq:trace} as the maximum absolute pairing with arrays $J_+,J_-$, indexed by $(\beta,\alpha)$, satisfying
\begin{equation}\label{eq:J}
\norm{J_+}_F^2+\norm{J_-}_F^2=1.
\end{equation}
Introduce coefficient matrices, distinct from the physical spaces $H_g$,
\begin{equation}\label{eq:K}
K_0=\sqrt aJ_++\sqrt bJ_-,\qquad
K_1=\sqrt aJ_+-\sqrt bJ_-.
\end{equation}
Let $p=\norm{K_0}_F^2$, $q=\norm{K_1}_F^2$, $S=p+q$ and $u=\Tr(K_0^\dagger K_1)$. Expanding~\eqref{eq:K} gives
\begin{equation}\label{eq:constraint}
S-2\nu\operatorname{Re}u=1-\nu^2.
\end{equation}
Define
\begin{equation}\label{eq:C}
\begin{aligned}
C_\alpha&=\sum_\beta\bigl[\overline{(K_0)_{\beta\alpha}}B_\beta P_0
+\overline{(K_1)_{\beta\alpha}}B_\beta P_1\bigr],\\
C&=[C_1\ \cdots\ C_{r_E}].
\end{aligned}
\end{equation}
The vertical stack $A_{\rm st}$ of the $A_\alpha$ obeys $A_{\rm st}^\dagger A_{\rm st}=I_3$, including for a genuinely noisy encoder. The dual pairing is $\Tr(CA_{\rm st})$, so nuclear-norm duality yields
\begin{equation}\label{eq:encoderbound}
3\sqrt F\le\max_{J_+,J_-}\norm C_1.
\end{equation}
For the rest of the converse, fix dual arrays attaining the maximum on the right side of~\eqref{eq:encoderbound}; they exist by continuity on the finite-dimensional unit sphere~\eqref{eq:J}. All subsequent $C,p,q,S,u,z$ and $\phi$ refer to this fixed choice. In particular, the scalar bound below is not asserted for every dual-array choice.

For fixed coefficients, polar decomposition also attains the stack optimization. Its index $\alpha$ represents all encoder Kraus operators; it does not give that index to the physical decoder. The converse only needs~\eqref{eq:encoderbound} and never divides by $\sqrt F$, including when $F=0$.

\subsection{A mixed-Kraus spectral-tail bound}
\begin{lemma}[One sector]\label{lem:one}
Let $D_i:\C^2\to\C^3$ satisfy $\sum_iD_i^\dagger D_i=I_2$. For $\lambda_i\ge0$ with $\sum_i\lambda_i=1$, put $X=\sum_i\lambda_iD_iD_i^\dagger$. Then
\begin{equation}\label{eq:onetail}
\Tr X-\lambda_{\max}(X)\le1.
\end{equation}
If $\Tr X>1$, choose a largest weight $t=\lambda_0$, and set $A=D_0D_0^\dagger$, $r=\Tr A$. Then $t>1/2$, $r>1$, $A\le I_3$, $\rank A=2$, and
\begin{equation}\label{eq:auxone}
X\ge tA,\quad \Tr X\le tr+(1-t)(2-r),\quad \lambda_2(A)\ge r-1.
\end{equation}
\end{lemma}
\begin{proof}
Completeness gives $\sum_i\Tr D_iD_i^\dagger=2$. If $t\le1/2$, then $\Tr X\le2t\le1$. Otherwise every other weight is at most $1-t$, giving the trace estimate in~\eqref{eq:auxone}. Since $D_0^\dagger D_0\le I_2$, we have $A\le I_3$, $\rank A\le2$, and $0\le r\le2$. Thus $\lambda_{\max}(X)\ge tr/2$ and
\begin{align*}
\Tr X-\lambda_{\max}(X)
&\le tr/2+(1-t)(2-r)\\
&=\frac r2t+\left(1-\frac r2\right)2(1-t)\le1.
\end{align*}
The last expression is a convex combination of two numbers at most one. If $\Tr X>1$, the trace estimate $2(1-t)+(2t-1)r$ forces $r>1$. The eigenvalues of $A$ are at most one, so its rank is two and its second eigenvalue is at least $r-1$.
\end{proof}

\begin{lemma}[Two sectors]\label{lem:two}
Let $X,Y$ each have the form in Lemma~\ref{lem:one}, with independently chosen complete Kraus families and weights. For $p,q\ge0$,
\begin{equation}\label{eq:twotail}
\lambda_2(pX+qY)+\lambda_3(pX+qY)\le p+q.
\end{equation}
No commutativity is required.
\end{lemma}
\begin{proof}
If $\Tr X\le1$, positivity and~\eqref{eq:onetail} give
\begin{align*}
\Tr(pX+qY)&-\lambda_{\max}(pX+qY)\\
&\le p\Tr X+q[\Tr Y-\lambda_{\max}(Y)]\\
&\le p+q.
\end{align*}
The same argument applies with $X,Y$ exchanged and includes zero weights. Otherwise use~\eqref{eq:auxone} for both, with triples $(t,A,r)$ and $(v,B,s)$. The rank-two support planes of $A,B$ intersect in $\C^3$. A common unit vector has quadratic forms at least $r-1,s-1$, respectively. Hence
\[
\lambda_{\max}(pX+qY)\ge pt(r-1)+qv(s-1).
\]
Subtracting this from the two trace estimates bounds the lower-two-eigenvalue sum by
\[
p\{t+(1-t)(2-r)\}+q\{v+(1-v)(2-s)\}\le p+q,
\]
because $r,s>1$.
\end{proof}

Apply these lemmas to $C$ as follows. Put $\rho_g=K_gK_g^\dagger$. Orthogonality $P_0P_1=0$ eliminates cross-sector products in $CC^\dagger$. If $\rho_g=U\diag(w_i)U^\dagger$, define sector Kraus operators explicitly by
\begin{equation}\label{eq:rotate}
D_i=\sum_\beta\overline{U_{\beta i}}\,B_\beta\big|_{H_g}.
\end{equation}
Unitary remixing preserves $\sum_iD_i^\dagger D_i=I_2$. The sector contribution is $\sum_iw_iD_iD_i^\dagger$. After normalizing the nonzero weights by $p$ or $q$, Lemma~\ref{lem:two} therefore gives
\begin{equation}\label{eq:singtail}
s_2(C)^2+s_3(C)^2\le S.
\end{equation}
A zero coefficient density contributes zero and requires no division. This is the dimension-sensitive step: it uses the intersection of two planes in a three-dimensional output. It permits mixed coefficient densities and arbitrary decoder Kraus rank.

\subsection{The common-decoder bound}
The tail bound used only completeness inside each sector. A second bound retains the requirement that both sectors form one complete decoder. For a unit output vector $v$, let
\begin{equation}\label{eq:T}
(T_v)_{\beta h}=\bra vB_\beta\ket h,\qquad
S_g=T_vP_gT_v^\dagger.
\end{equation}
The decoder Stinespring map is an isometry, so $T_v$ is a contraction and $S_0+S_1\le I$. The complex conjugations in~\eqref{eq:C} imply exactly
\begin{equation}\label{eq:helstrom}
\begin{aligned}
\bra vCC^\dagger\ket v
&=\Tr(\rho_0S_0+\rho_1S_1)\\
&\le\frac{S+\norm{\rho_0-\rho_1}_1}{2}.
\end{aligned}
\end{equation}
To verify the inequality, add the unused positive effect to either outcome, which cannot decrease this expression. For a binary POVM $M,I-M$, the objective is $\Tr\rho_1+\Tr[(\rho_0-\rho_1)M]$, at most $\Tr\rho_1+\Tr(\rho_0-\rho_1)_+$. This is the usual binary-discrimination variational bound.

The vectors $\vecop K_0$ and $\vecop K_1$ purify $\rho_0$ and $\rho_1$, with norms squared $p,q$ and overlap $u$. The difference of their rank-one operators has trace norm
\[
\sqrt{(p+q)^2-4|u|^2}.
\]
This follows by diagonalizing on their span: the sum of the two eigenvalues is $p-q$, and their product is $|u|^2-pq\le0$. The formula also holds for a zero or proportional vector. Partial trace contracts the trace norm on Hermitian operators; its variational formula proves this by lifting every output contraction to a contraction tensored with the identity. Consequently,
\begin{equation}\label{eq:top}
s_1(C)^2\le A:=\frac{S+\sqrt{S^2-4|u|^2}}{2}.
\end{equation}
The radical is real because $|u|\le\sqrt{pq}\le S/2$. Combining~\eqref{eq:singtail} with Cauchy--Schwarz gives
\begin{equation}\label{eq:nuclear}
\norm C_1\le\sqrt A+\sqrt{2S}.
\end{equation}
Independent sector norm bounds alone would not retain the coherence information used in~\eqref{eq:top}.

\subsection{An exact scalar closure}
By~\eqref{eq:constraint}, $S>0$ for $\nu<1$. Set $z=2\operatorname{Re}u/S\in[-1,1]$. Substituting $S=(1-\nu^2)/(1-\nu z)$ and using $|u|\ge|\operatorname{Re}u|$ in~\eqref{eq:nuclear} bounds~\eqref{eq:encoderbound} by
\begin{equation}\label{eq:zbound}
9F\le\frac{1-\nu^2}{2(1-\nu z)}
\left(2+\sqrt{1+\sqrt{1-z^2}}\right)^2.
\end{equation}
For fixed $|z|$, this expression is no larger at negative $z$ than at positive $z$. Write $|z|=\sin2\phi$, $0\le\phi\le\pi/4$. The resulting upper bound is
\begin{equation}\label{eq:Tphi}
T_\nu(\phi)=\frac{(1-\nu^2)(\sqrt2+\cos\phi)^2}{1-\nu\sin2\phi}.
\end{equation}
A direct expansion using $\cos^2\phi+\sin^2\phi=1$ gives the identity
\begin{equation}\label{eq:square}
g_\nu(\phi)-T_\nu(\phi)=
\frac{[\nu(\cos\phi+\sqrt2\cos2\phi)-\sin\phi]^2}
{1-\nu\sin2\phi}\ge0.
\end{equation}
The denominator is positive for $\nu<1$. Taking the maximum in~\eqref{eq:G} proves the converse for every encoder and decoder jointly. At $\nu=1$, use $F\le1$ directly rather than the possibly singular quotient~\eqref{eq:Tphi}. Section~\ref{sec:attain} attains one there. This completes the proof of Theorem~\ref{thm:main}.

\subsection{One simultaneous dual attainer}\label{sec:dualsaturation}
The construction also explains equality throughout the converse. For $0\le\nu<1$, put $\theta=\theta_\nu$, $c=\cos\theta$, $s=\sin\theta$, and
\[
\eta=\frac{1-\nu^2}{2(1-\nu\sin2\theta)},\qquad
K_0=\sqrt\eta\begin{pmatrix}c\\s\end{pmatrix},\quad
K_1=\sqrt\eta\begin{pmatrix}s\\c\end{pmatrix}.
\]
There is one encoder Kraus index and two decoder indices. Inverting~\eqref{eq:K} gives $J_+=(K_0+K_1)/(2\sqrt a)$ and $J_-=(K_0-K_1)/(2\sqrt b)$. Here $p=q=\eta$, $S=2\eta$ and $u=\eta\sin2\theta$, so~\eqref{eq:constraint} holds and the dual arrays satisfy~\eqref{eq:J}.

For the complete decoder~\eqref{eq:B},
\[
C=\sqrt\eta\begin{pmatrix}1&0&0&0\\0&c&c&0\\0&0&0&1\end{pmatrix},\qquad
(s_1,s_2,s_3)=\sqrt\eta(\sqrt2c,1,1).
\]
Thus $s_2^2+s_3^2=S$ and $s_1^2=A$ in~\eqref{eq:top}; the two lower singular values are equal, saturating the Cauchy--Schwarz step as well. Moreover $CW=\sqrt\eta\diag(1,\sqrt2c,1)\succeq0$, so the same balanced encoder realizes the nuclear-norm support function. Consequently,
\[
\begin{aligned}
|\Tr(CW)|^2=\norm C_1^2
&=\eta(2+\sqrt2c)^2=T_\nu(\theta)\\
&=g_\nu(\theta)=9G(\nu).
\end{aligned}
\]
The last equality is exactly the vanishing square in~\eqref{eq:square} at~\eqref{eq:stationary}. One normalized dual pair and one complete protocol therefore saturate the full joint bound, not merely separate best responses. At $\nu=1$ use the direct endpoint argument above, not the singular formulas for $J_-$ or $\eta$.

\section{The boundary and its limits}\label{sec:corproof}
For a fixed pair, linearity of~\eqref{eq:noise} gives $9F(\nu)=x+\nu y$. For the complete family~\eqref{eq:W}--\eqref{eq:B},
\begin{equation}\label{eq:parametric}
\begin{aligned}
x_\theta&=3+2\sqrt2\cos\theta,\\
y_\theta&=2\sqrt2\sin\theta+2\sin2\theta\\
&=\frac{x_\theta-1}{2}\sqrt{8-(x_\theta-3)^2}.
\end{aligned}
\end{equation}
For $5<x<3+2\sqrt2$, choose $\theta=\arccos[(x-3)/(2\sqrt2)]$ and choose $\nu>0$ by~\eqref{eq:stationary}. Theorem~\ref{thm:main} gives $x+\nu y\le9G(\nu)=x+\nu y_\theta$, proving~\eqref{eq:boundary}. At $x=5$, the bound $F(1)\le1$ gives $y\le4$. At $x=3+2\sqrt2$, let $\nu\downarrow0$ in the support inequality. Equation~\eqref{eq:stationary} gives $\theta_\nu=O(\nu)$, hence $G(\nu)=G(0)+O(\nu^2)$ and $y\le0$. These steps require no sign assumption on $y$.

If $x<5$, the same endpoint inequality instead gives
\begin{equation}\label{eq:lowx}
x+\nu y\le(1-\nu)x+9\nu\le5+4\nu\le9G(\nu).
\end{equation}
Thus the restricted domain of the curved boundary omits no potential violation of the joint frontier.

The implicit function equation $\sin\theta-\nu(\cos\theta+\sqrt2\cos2\theta)=0$ has nonzero $\theta$ derivative at $(0,0)$. Its analytic local solution is odd under simultaneous sign reversal of $\nu,\theta$, giving
\[
\theta_\nu=(1+\sqrt2)\nu+O(\nu^3).
\]
Substitute this in~\eqref{eq:G}. The quadratic coefficient in its numerator is $-\sqrt2(1+\sqrt2)^2+(2\sqrt2+4)(1+\sqrt2)=4+3\sqrt2$; parity removes cubic terms. This proves~\eqref{eq:expansion} and the corollary.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{boundary.pdf}
\caption{The attained upper boundary in the explicitly restricted interval $5\le x\le3+2\sqrt2$. The displayed tangents have $\nu=0.25$ and $0.6$; each line $x+\nu y=9G(\nu)$ supports the boundary. The plot does not assert that every protocol has $x\ge5$, or that its coherence gain $y$ is nonnegative.}\label{fig:boundary}
\end{figure}

\subsection{Full-rank near-attainers}
For $0<\epsilon\le1$ consider
\begin{equation}\label{eq:noisyE}
\E_\epsilon(\rho)=(1-\epsilon)W\rho W^\dagger+
\epsilon\Tr(\rho)I_4/4.
\end{equation}
The effects are $(1-\epsilon)W^\dagger P_gW+(\epsilon/2)I_3$, whose smallest eigenvalue is $\epsilon/2$. Both are strictly full rank. With the optimizing complete recovery,
\begin{equation}\label{eq:noisypayoff}
F(\E_\epsilon,\R_{\theta_\nu};\nu)=(1-\epsilon)G(\nu)+\epsilon/9.
\end{equation}
Indeed, the replacement part produces a constant logical output $\sigma$, whose Bell overlap is $\bra{\Phi_3}(I_3/3\otimes\sigma)\ket{\Phi_3}=1/9$. This supplies explicit full-rank cases covered by the theorem and rules out a uniform positive gap based solely on effect rank.

\subsection{Why separate optima do not suffice}
The Bell objective is bilinear in the encoder and decoder Choi matrices. Expanding around separate best responses leaves a cross term in the two deviations, with no fixed sign. Separate optimality or convergence of alternating optimization therefore does not certify the joint optimum; the spectral proof bounds the complete pair.

The proof is dimension-specific. Rank-three supports in a four-dimensional output still intersect in a plane, but the mixed-trace cases do not obey the same tail estimate. Section~\ref{sec:d4} gives an exact obstruction and separates it from the unresolved transmission optimum.

\section{A genuinely classical finite alphabet}\label{sec:classical}
We next allow a logical dimension $D$ and memory dimension $1\le d\le D$. The physical record $g\in\{1,\ldots,m\}$ is classical, and is the complete decoder-visible input-dependent message. Encoder and conditional decoder Kraus operators obey
\begin{equation}\label{eq:classicalmodel}
\begin{gathered}
A_{g\alpha}:\C^D\to\C^d,\qquad B_{g\beta}:\C^d\to\C^D,\\
\sum_{g,\alpha}A_{g\alpha}^\dagger A_{g\alpha}=I_D,\qquad
\sum_\beta B_{g\beta}^\dagger B_{g\beta}=I_d.
\end{gathered}
\end{equation}
The Bell fidelity is
\begin{equation}\label{eq:classicalF}
D^2F=\sum_{g,\alpha,\beta}|\Tr B_{g\beta}A_{g\alpha}|^2.
\end{equation}
There is one decoder per announced $g$, not one per unannounced $\alpha$. Refining every Kraus index into a transmitted label would change the allowed resource. This is the established hybrid CPTP architecture $M_d\otimes\C^m=\bigoplus_g M_d$. Bluhm, Rauber, and Wolf show that any composite channel through this architecture can be realized with at most $D^4$ labels~\cite[Lemma 5.2]{bluhm}; that sufficiency bound does not optimize Bell fidelity at a prescribed smaller alphabet.

\subsection{Fixed-effect compression}
For $X\succeq0$ define
\begin{equation}\label{eq:hd}
h_d(X)=\left(\sum_{i=1}^{d}\sqrt{\lambda_i^\downarrow(X)}\right)^2.
\end{equation}
\begin{theorem}[Fixed-effect form of Farber--Gour]\label{thm:fixed}
For any positive operator $X\succeq0$,
\begin{equation}\label{eq:fixed}
\max_{\substack{\sum_\alpha A_\alpha^\dagger A_\alpha=X\\
\sum_\beta B_\beta^\dagger B_\beta=I_d}}
\sum_{\alpha,\beta}|\Tr B_\beta A_\alpha|^2=h_d(X).
\end{equation}
This is a fixed-effect corollary of Farber and Gour's general-source noiseless-compression theorem~\cite[Theorem 5]{farbergour}. Their source fidelity is a root fidelity, whereas~\eqref{eq:fixed} is a squared trace payoff.
\end{theorem}
For clarity, we give both the precise source correspondence and a self-contained proof. For $X\ne0$ set $c_X=\Tr\sqrt X$ and $\rho_X=\sqrt X/c_X$. Let $X^{+1/2}$ denote the pseudoinverse square root. Then $C_\alpha=A_\alpha X^{+1/2}$ satisfies $\sum C_\alpha^\dagger C_\alpha=\Pi_{\supp X}$ and $C_\alpha\sqrt X=A_\alpha$. Complete this encoder on $\ker X$ with Kraus operators annihilating $\sqrt X$. Theorem 5 of Ref.~\cite{farbergour} states that optimal root source fidelity through dimension $d$ equals $\sum_{i=1}^d\lambda_i(\rho_X)$. Squaring its bound gives
\begin{equation}\label{eq:FGcorrespondence}
\begin{aligned}
\sum_{\alpha,\beta}|\Tr B_\beta A_\alpha|^2
&=c_X^2\sum_{\alpha,\beta}|\Tr B_\beta C_\alpha\rho_X|^2\\
&\le c_X^2\left(\sum_{i=1}^d\lambda_i(\rho_X)\right)^2=h_d(X).
\end{aligned}
\end{equation}
The completion terms contribute zero. Rank at most $d$ can also be handled by transmitting the support exactly; $X=0$ is trivial.

\begin{proof}[Self-contained proof of Theorem~\ref{thm:fixed}]
Apply Frobenius duality to the array $Z_{\alpha\beta}=\Tr B_\beta A_\alpha$. A singular-value decomposition of its dual coefficient array, with separate unitary remixings of the encoder and decoder Kraus lists, reduces the linear pairing to $\sum_i c_i\Tr B_iA_i$, where $c_i\ge0$ and $\sum_i c_i^2=1$. Zero padding allows equal list lengths. These remixings preserve the two completeness conditions; they are not measurements or postselection.

Stack $A_i$ vertically into $A_{\rm st}$ and concatenate $c_iB_i$ into $C$. Since $A_{\rm st}^\dagger A_{\rm st}=X$, polar decomposition and the singular-value trace inequality give
\begin{equation}\label{eq:fixedtrace}
|\Tr CA_{\rm st}|\le\norm{\sqrt X C}_1
\le\sum_i\sqrt{\lambda_i(X)}\,s_i(C).
\end{equation}
Each $B_i$ is a contraction, so $CC^\dagger=\sum_i c_i^2B_iB_i^\dagger\le I_D$. Also
\begin{align*}
\norm C_1&\le\sum_i c_i\norm{B_i}_1
\le\left(\sum_i\norm{B_i}_1^2\right)^{1/2}\\
&\le\left(d\sum_i\norm{B_i}_F^2\right)^{1/2}=d.
\end{align*}
Therefore $0\le s_i(C)\le1$ and $\sum_i s_i(C)\le d$. The last linear expression in~\eqref{eq:fixedtrace} is at most the sum of the largest $d$ square-root eigenvalues. Squaring proves the converse.

For attainment, diagonalize $X=\sum_i\lambda_i\ket{e_i}\bra{e_i}$. Use the single isometric decoder $B=\sum_{i\le d}\ket{e_i}\bra i$ and encoder Kraus operators
\[
A_0=\sum_{i\le d}\sqrt{\lambda_i}\ket i\bra{e_i},\qquad
A_i=\sqrt{\lambda_i}\ket1\bra{e_i}\quad(i>d).
\]
Their effect is $X$. The first trace is $\sum_{i\le d}\sqrt{\lambda_i}$ and every other trace is zero. Those residual outcomes remain in the channel; none is discarded from the denominator.
\end{proof}

In a complete instrument each $X_g$ is an effect, $0\preceq X_g\preceq I_D$. Applying the theorem independently to every announced branch yields the exact reduction
\begin{equation}\label{eq:effects}
F_*(D,d,m)=\frac1{D^2}\max_{\substack{X_g\succeq0\\\sum_gX_g=I_D}}
\sum_g h_d(X_g).
\end{equation}
The effects need not commute in general. The reduction is not, by itself, a solution for every fixed alphabet size.

\subsection{The exact two-label deficit}
\begin{theorem}[Binary classical record]\label{thm:binary}
Let $1\le d\le D$. When the full transmitted record has at most two values,
\begin{equation}\label{eq:binary}
F_*(D,d,2)=
\begin{cases}
\dfrac{2k^2+2\sqrt2k\ell+\ell^2}{D^2},&d\le D\le2d,\\[4pt]
\dfrac{2d^2}{D^2},&D\ge2d,
\end{cases}
\end{equation}
where $k=D-d$ and $\ell=2d-D$ in the first case. In particular,
\begin{equation}\label{eq:recordprofile}
F_*(3,2,m)=
\begin{cases}
4/9,&m=1,\\
(3+2\sqrt2)/9,&m=2,\\
2/3,&m\ge3.
\end{cases}
\end{equation}
Thus two labels give a strict deficit below the unrestricted-classical qubit ceiling $2/3$. Exactly three announced labels are necessary and sufficient to attain that ceiling for the maximally mixed qutrit.
\end{theorem}
\begin{proof}
The effects are $X$ and $I-X$, hence commute automatically. Order the eigenvalues of $X$ decreasingly. If $D\ge2d$, the top $d$ positions for $X$ and bottom $d$ positions for $I-X$ are disjoint. Each $h_d$ is at most $d^2$. Set the first $d$ eigenvalues to one and last $d$ to zero to attain both bounds.

If $d\le D\le2d$, there are $k$ exclusively top eigenvalues, $k$ exclusively bottom eigenvalues, and $\ell$ shared positions. Push the first $k$ to one and last $k$ to zero without harming the other term. For the remaining $t_i\in[0,1]$ put $A=\sum_i\sqrt{t_i}$, $B=\sum_i\sqrt{1-t_i}$. The numerator is $(k+A)^2+(k+B)^2$. The unit vectors $(\sqrt{t_i},\sqrt{1-t_i})$ give $A+B\le\sqrt2\ell$ and $A^2+B^2\le\ell^2$. Hence
\begin{align*}
&2(k+\ell/\sqrt2)^2-[(k+A)^2+(k+B)^2]\\
&\quad=2k(\sqrt2\ell-A-B)+\ell^2-A^2-B^2\ge0.
\end{align*}
Every $t_i=1/2$ attains equality. This proves~\eqref{eq:binary}, with agreement at $D=2d$ and value one at $D=d$.

For one record,~\eqref{eq:effects} has $X=I_D$, giving $d^2/D^2$. For any number of labels, each final Kraus $K=B_{g\beta}A_{g\alpha}$ has rank at most $d$. Thus
\[
|\Tr K|^2\le\norm K_1^2\le d\Tr K^\dagger K,
\]
and summing gives $F\le d/D$. For $D=3,d=2$, the three effects $X_j=(I_3-\ket j\bra j)/2$ attain $2/3$: their square roots factor through a qubit and are complete. Extra labels can be unused. This proves~\eqref{eq:recordprofile}.
\end{proof}

Kuperberg gives the one-record and largest-block ceilings~\cite{kuperberg}; Farber--Gour evaluates the free-classical optimum for general sources~\cite[Theorem 7]{farbergour}. Kuperberg's hybrid H\"older bound specializes here to $F\le(d/D)m^{1/p}$, $1\le p\le\infty$, whose best value $d/D$ cannot distinguish two from three qutrit labels. Farber--Gour's attaining construction has at most $r-k$ nonzero-probability outcomes, with $r,k$ defined there, but leaves minimum classical cost undetermined~\cite[p.~13]{farbergour}. Equation~\eqref{eq:recordprofile} determines only the minimum alphabet cardinality for this qutrit source, not a general minimum communication cost.

Our normalization uses Kuperberg's Kraus-trace expression~\cite[Eq.~(4)]{kuperberg}. His surrounding trace-distance convention is not needed here: for pure states $\rho,\sigma$, $1-\tfrac12\norm{\rho-\sigma}_1=1-\sqrt{1-F}$ generally differs from squared overlap $F$.

\section{Rare additional classical labels}\label{sec:tail}
Return to $D=3,d=2$. Relabel the two ordinary values as $g=0,1$, with additional labels $g\ge2$. Allow any finite or countable tail of these additional labels. Its probability on the ideal maximally mixed source is
\begin{equation}\label{eq:ptail}
p_{\rm tail}=\frac13\sum_{g\ge2}\Tr X_g.
\end{equation}
The constraint is $p_{\rm tail}\le p$, not a conditioned-success probability.
\begin{theorem}[Exact rare-label frontier]\label{thm:tail}
Under~\eqref{eq:classicalmodel} with $p_{\rm tail}\le p$,
\begin{equation}\label{eq:tail}
F_{\rm tail}(p)=
\begin{cases}
\dfrac{3+3p+2\sqrt{2-3p}}9,&0\le p\le1/3,\\[4pt]
2/3,&1/3\le p\le1.
\end{cases}
\end{equation}
The bound permits noncommuting effects and arbitrary splitting of the tail. One additional label attains it.
\end{theorem}
\begin{proof}
Set $X=X_0$, $Y=X_1$ and $T=\sum_{g\ge2}X_g$, with $t=\Tr T=3p_{\rm tail}$. Let $X$ have eigenvalues $a\ge b\ge c$ and $Y$ have $u\ge v\ge w$. Since $X+Y\le I_3$, the two top-two eigenspaces intersect, giving $b+v\le1$. Put $A=a+u$, $B=b+v$. Then $A+B\le3-t$, $B\le1$, and
\begin{align*}
h_2(X)+h_2(Y)
&=A+B+2(\sqrt{ab}+\sqrt{uv})\\
&\le A+B+2\sqrt{AB}.
\end{align*}
For $0\le t\le1$, increase $A$ until $A+B=3-t$. The product $B(3-t-B)$ increases up to $(3-t)/2\ge1$, so its allowed maximum is at $B=1$. Therefore the ordinary labels contribute at most $3-t+2\sqrt{2-t}$.

Every tail effect obeys $h_2(X_g)\le2\Tr X_g$ by Cauchy--Schwarz. Their total is at most $2t$, including a countable tail by monotone summation. Hence
\[
9F\le3+t+2\sqrt{2-t}.
\]
This is increasing for $0\le t\le1$, since its derivative is $1-1/\sqrt{2-t}\ge0$. If $p\le1/3$, substitute $t\le3p$. For larger budgets use the established $F\le2/3$ bound.

To attain the first branch put $t=3p$ and take
\begin{equation}\label{eq:tailattain}
\begin{aligned}
X_0&=\diag(1/2,1-t/2,0),\\
X_1&=\diag(1/2,0,1-t/2),\\
X_2&=\diag(0,t/2,t/2).
\end{aligned}
\end{equation}
They sum to $I_3$, have probabilities $(1-p)/2,(1-p)/2,p$, and have rank at most two. Factor each final Kraus $\sqrt{X_g}$ through a qubit, retaining every outcome. The trace payoff is $2(\sqrt{1/2}+\sqrt{1-t/2})^2+2t=3+t+2\sqrt{2-t}$. For $p\ge1/3$ use the $p=1/3$ instrument.
\end{proof}

The curve in~\eqref{eq:tail} is nondecreasing and concave, with zero left derivative at $p=1/3$ and a constant continuation. Thus input-independent shared randomness under an average ideal-source tail budget cannot improve it: for seed $s$ with ideal-source tail probability $p_s$, Jensen's inequality gives $\mathbb E F_s\le\mathbb E F_{\rm tail}(p_s)\le F_{\rm tail}(\mathbb E p_s)$. The classical model must hold conditional on every seed.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{tail.pdf}
\caption{An extra classical label closes the binary deficit as its allowed ideal-source probability rises from zero to $1/3$. The absolute endpoint gain is $(3-2\sqrt2)/9\simeq0.0191$, and the plateau continues to $p=1$. The exact curve allows arbitrary finite or countable tails. The parameter $p$ bounds the total ideal-source probability of additional labels, not the residual coherence $\nu$ in Fig.~\ref{fig:frontier}; no joint two-parameter frontier is asserted.}\label{fig:tail}
\end{figure}

If an actual source marginal $\sigma$ has trace distance $\tfrac12\norm{\sigma-I_3/3}_1\le\delta$, then its tail probability differs from~\eqref{eq:ptail} by at most $\delta$, because $0\le T\le I_3$. Thus an observed-source upper bound on the tail requires this correction before it is substituted for $p$. A displayed histogram alone cannot rule out additional decoder-visible information.

\section{A different perfect-pass minimax problem}\label{sec:minimax}
For comparison, permit the reader to output a qutrit or an orthogonal erasure flag. Erasure is generated after the cut, contributes zero score, and remains in the denominator. Let $s$ be the total non-erased probability and $F$ the unconditional Bell overlap. To specify the comparison test, choose a weighted complex projective two-design $\{w_j,\ket{\psi_j}\}$ with $\sum_jw_j=1$. After encoding, measure the isolated reference with POVM $\{3w_j\ket{\bar\psi_j}\bra{\bar\psi_j}\}$ and test the logical output with the projector $\ket{\psi_j}\bra{\psi_j}$ conditional on $j$; erasure fails. The reference measurement satisfies $\sum_j3w_j\ket{\bar\psi_j}\bra{\bar\psi_j}=I_3$, and neither its result nor any test setting is supplied to the encoder. This normalized conjugate comparison has score
\begin{equation}\label{eq:score}
q=\frac{s+3F}{4}.
\end{equation}
Indeed the Haar second moment is $(I+\mathrm{Swap})/[D(D+1)]$, so each successful Kraus $K$ contributes $[\Tr K^\dagger K+|\Tr K|^2]/[D(D+1)]$. Summing at $D=3$ gives~\eqref{eq:score}; a complex projective two-design has the same moment. Without erasure, $s=1$.

Define $\mathfrak R_0$ to be the readers admitting some coherent calibration encoder $\E_0$ with $\R\E_0=\iota\id_3$, including unit success, where $\iota$ embeds the qutrit in the enlarged output. The reader is now chosen to \emph{minimize} the largest noisy-encoder return, subject to perfect coherent pass.
\begin{proposition}[Qutrit perfect-pass minimax]\label{prop:minimax}
For $0\le\nu\le1$,
\begin{equation}\label{eq:minimax}
\begin{aligned}
\inf_{\R\in\mathfrak R_0}\sup_{\E\ \mathrm{CPTP}}F(\R\N_\nu\E)&=\frac{1+\nu}{2},\\
\inf_{\R\in\mathfrak R_0}\sup_{\E\ \mathrm{CPTP}}q(\R\N_\nu\E)&=\frac{7+5\nu}{12}.
\end{aligned}
\end{equation}
\end{proposition}
Appendix~\ref{app:minimax} gives the complete proof, including a separate score converse for arbitrary encoders. This proposition is not Theorem~\ref{thm:main}: it reverses the reader quantifier, constrains coherent calibration, and permits erasure. In the no-erasure transmission problem the score ceiling is $(1+3G(\nu))/4$, not the second line of~\eqref{eq:minimax}.

Perfect pass also plays a special role in the proof: exact reversibility forces the calibration encoder to be isometric in a $3\to4$ space. That argument does not apply to arbitrary approximate encoders in the main problem. Replacing perfect pass by a nonzero calibration error defines a further minimax problem not solved here.

\section{A four-dimensional obstruction}\label{sec:d4}
The dimension-sensitive step in Lemma~\ref{lem:two} does not extend directly to logical dimension $D=4$ and sector dimension $d=3$. The balanced-code benchmark in this case is
\begin{equation}\label{eq:G43}
\begin{aligned}
G_{4,3}(\nu)=\frac1{16}\max_{0\le\theta\le\pi/4}
\{6+4\sqrt2(\cos\theta+\nu\sin\theta)\\
{}+2\nu\sin2\theta\}.
\end{aligned}
\end{equation}
For an explicit realization, use logical groups $A,S_1,S_2,B$ and physical sector bases $(A,S_1,S_2)$ and $(S_1,S_2,B)$. Encode $A$ and $B$ into their respective sectors and encode each $S_j$ as the equal superposition of its two sector copies. The two recovery Kraus operators map the sector-0 $A$ column with coefficients $(c,s)$, the sector-1 $B$ column with coefficients $(s,c)$, and the two copies of each $S_j$ with coefficients $(1,0)$ and $(0,1)$, respectively. Here $c=\cos\theta$, $s=\sin\theta$. Completeness is immediate column by column; the Kraus trace formula gives~\eqref{eq:G43}. The optimization over arbitrary CPTP maps $\C^4\to\C^6\to\C^4$ is not proved equal to~\eqref{eq:G43} here. The following counterexample refutes an intermediate spectral inequality, not the fidelity benchmark.

\begin{proposition}[Failure of the four-dimensional squared tail]\label{prop:d4}
There are admissible auxiliary coefficients, complete sector Kraus families $\C^3\to\C^4$, coefficient densities, and one common CPTP decoder $\C^6\to\C^4$ for which the associated coefficient matrix satisfies
\[
s_3(C)^2+s_4(C)^2=\frac{15}{14}S>S,
\]
where $S$ is the sum of the two squared coefficient norms. Thus the direct four-dimensional replacement of~\eqref{eq:singtail} is false.
\end{proposition}
\begin{proof}
Write
\[
T=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\\0&0&0\end{pmatrix},\quad
M=\begin{pmatrix}\frac12&0&0\\0&\frac12&0\\0&0&0\\0&0&1\end{pmatrix},\quad
N=\begin{pmatrix}0&0&0\\0&0&0\\\frac{\sqrt3}2&0&0\\0&\frac{\sqrt3}2&0\end{pmatrix}.
\]
Then $T^\dagger T=I_3$ and $M^\dagger M+N^\dagger N=I_3$. Set $X=TT^\dagger$ and $Y=\tfrac34MM^\dagger+\tfrac14NN^\dagger$. These are normalized weighted sector outputs. Direct multiplication gives
\begin{equation}\label{eq:countergram}
\tfrac34X+Y=\tfrac{15}{16}I_4.
\end{equation}
All four eigenvalues coincide, and the lower-two sum is $15/8>7/4$.

To check the common-decoder constraint, use sector-first order and choose $B_0=[T\ 0]$, $B_1=[0\ M]$, $B_2=[0\ N]$. Their input Gram matrices sum to $I_6$. Choose
\[
K_0=\begin{pmatrix}\sqrt3/2&0\\0&0\\0&0\end{pmatrix},\qquad
K_1=\begin{pmatrix}0&0\\\sqrt3/2&0\\0&1/2\end{pmatrix}.
\]
They have squared norms $p=3/4$, $q=1$ and overlap $u=0$. Formula~\eqref{eq:C}, with the new dimensions, gives $CC^\dagger=\tfrac34X+Y$. Hence $S=7/4$ and the tail ratio is $15/14$.
For every $0\le\nu<1$, multiply both coefficient matrices by $\sqrt{4(1-\nu^2)/7}$. This enforces~\eqref{eq:constraint} and preserves the strict ratio. Inverting~\eqref{eq:K} yields admissible dual arrays. The example therefore survives both common-decoder completeness and coefficient normalization.
\end{proof}

The witness also embeds into an ordinary deterministic encoder. With the unscaled $C=[C_0\ C_1]$ above, put
\[
A_\alpha=\frac4{\sqrt{15}}C_\alpha^\dagger.
\]
These two $6$-by-$4$ Kraus matrices obey $\sum_\alpha A_\alpha^\dagger A_\alpha=I_4$. With the displayed decoder their Bell fidelity is
\[
F=\frac35,
\]
independent of $\nu$: every decoder Kraus operator is supported in one sector, so $\R\N_\nu=\R$. Since $F<5/8<G_{4,3}(0)$, the pair does not violate the operational benchmark.

The auxiliary quantifier is essential. Section~5.1 fixes arrays maximizing the nuclear norm for a given decoder. The present normalized arrays have
\[
\norm C_1^2=\frac{60}{7}(1-\nu^2).
\]
This is the auxiliary dual value for these coefficients, not the physical trace payoff $16F=48/5$.
For the same decoder and the same two auxiliary columns, choose $K_1=0$ and the sole nonzero entry of $K_0$ to be $\sqrt{1-\nu^2}$ on $B_0$. These arrays also satisfy~\eqref{eq:constraint}, but yield $\norm C_1^2=9(1-\nu^2)$, strictly larger for every $\nu<1$. Thus the displayed witness arrays never maximize that objective. Proposition~\ref{prop:d4} refutes the universal tail inequality over admissible coefficients; by itself it leaves both a maximizer-restricted tail statement and the unrestricted fidelity optimum open. The former is resolved negatively by the different globally maximizing arrays in Section~\ref{sec:maximizer-tail}; the latter remains open.

The example belongs to a simple family: replace the two $1/2$ entries of $M$ by $\sqrt{1-t}$ and the two $\sqrt3/2$ entries of $N$ by $\sqrt t$. Put $\sqrt t$ in the nonzero entry of $K_0$ and use coefficients $\sqrt t,\sqrt{1-t}$ in $K_1$. For $0<t<1$, the same completeness calculation gives $CC^\dagger=t(2-t)I_4$ and $S=1+t$. The tail ratio is $2t(2-t)/(1+t)>1$ when $1/2<t<1$. Its maximum within this family is $8-4\sqrt3$, attained at $t=\sqrt3-1$; no global maximality is claimed.

A surviving case locates the obstruction more precisely. Let $X=\sum_i\lambda_iD_iD_i^\dagger$ and $Y=\sum_j\mu_jE_jE_j^\dagger$ be normalized weighted sector outputs, with both weight sums one and both sector Kraus families complete. External scales $p,q\ge0$ are separate. Suppose $\Tr X>2$ and $\Tr Y>2$. For $t=\max_i\lambda_i$, $A=D_0D_0^\dagger$ and $r=\Tr A$, completeness gives
\[
\Tr X\le tr+(1-t)(3-r).
\]
Also $\Tr X\le3t$, so $t>2/3$; the displayed bound then forces $r>2$. Thus $A$ is a rank-three contraction. Apply the same reasoning to $Y$, obtaining $v,B,s$. Choose a rank-two projection $Q$ inside the intersection of their rank-three supports in $\C^4$. The remaining support dimension is one, so $\Tr(QA)\ge r-1$ and $\Tr(QB)\ge s-1$. The variational principle for the top-two eigenvalue sum gives
\[
\lambda_1(pX+qY)+\lambda_2(pX+qY)
\ge pt(r-1)+qv(s-1).
\]
Subtracting this bound from the trace estimates leaves the sector terms $t+(1-t)(3-r)\le1$ and $v+(1-v)(3-s)\le1$. Consequently the lower-two tail is at most $p+q$ in this high-trace regime. The counterexample has normalized sector traces $3$ and $3/2$, outside that regime; changing $p$ does not change those normalized traces.

\subsection{A globally maximizing obstruction}\label{sec:maximizer-tail}
The preceding witness does not maximize the auxiliary objective. We now close that remaining quantifier gap for the same complete decoder family. This is not a solution of the joint transmission problem: the decoder below is deliberately fixed, and its optimal fidelity lies below the balanced benchmark.

Put $z=\sqrt7$ and define
\begin{align}
 t&=(z-1)/2,& a&=3z/(3z+1),\notag\\
 q_1&=\frac{a}{7(2-t)},&p&=a-(1-t)q_1,&q_2&=\frac{(1-t)q_1}{t}.
\end{align}
Here $p,q_1,q_2$ are coefficient weights, not noise probabilities. Define the $4\times3$ matrices
\begin{equation}
 T=\begin{pmatrix}1&0&0\\0&1&0\\0&0&1\\0&0&0\end{pmatrix},
\end{equation}
\begin{equation}
 M=\begin{pmatrix}\sqrt{1-t}&0&0\\0&\sqrt{1-t}&0\\0&0&0\\0&0&1\end{pmatrix},\quad
 N=\begin{pmatrix}0&0&0\\0&0&0\\\sqrt t&0&0\\0&\sqrt t&0\end{pmatrix}.
\end{equation}
The decoder has Kraus operators $B_0=[T\;0]$, $B_1=[0\;M]$, $B_2=[0\;N]$. Since $T^\dagger T=I_3$ and $M^\dagger M+N^\dagger N=I_3$, it is complete. Its sector-supported Kraus operators also give the channel identity $\R\N_\nu=\R$ on all input operators for every $0\le\nu\le1$.

\begin{theorem}[Failure even for every auxiliary maximizer]\label{thm:maximizer-tail}
For this fixed decoder and every $0\le\nu<1$, the maximum of $\norm C_1^2$ over all finite complex auxiliary arrays satisfying~\eqref{eq:constraint} is $9+3/\sqrt7$. Three columns attain it. Every maximizing array has
\begin{equation}\label{eq:maximizer-gram}
 CC^\dagger=H:=\diag(a,a,a,a/7),\qquad S=1+\nu^2.
\end{equation}
Consequently, with $R_*=24/(21+\sqrt7)$, every maximizer violates
\begin{equation}
 s_3(C)^2+s_4(C)^2\le S
\end{equation}
whenever $0\le\nu<\sqrt{R_*-1}$. This includes a nonempty interval of strictly positive coherence. The optimum over all deterministic CPTP encoders for this decoder is
\begin{equation}\label{eq:fixed-decoder-optimum}
 \max_\E F(\E,\R;\nu)=\frac{9+3/\sqrt7}{16},\qquad 0\le\nu\le1.
\end{equation}
It is strictly below the balanced-code benchmark, so no unrestricted joint optimum is asserted.
\end{theorem}
\begin{proof}
We give the all-array certificate, its equality conditions, and the physical encoder separately. The identities $z=1+2t$ and $t^2+t=3/2$ imply $1/2<t<1$. All three weights are positive, and direct algebra gives
\begin{equation}\label{eq:max-weight-identities}
 p+(1-t)q_1=p+tq_2=a,\qquad q_1+tq_2=a/7.
\end{equation}
Set $W=H^{-1/2}=\diag(1,1,1,z)/\sqrt a$. The identities imply $H=pTT^\dagger+q_1MM^\dagger+q_2NN^\dagger$, while
\begin{align}
 \Tr(WTT^\dagger)&=3/\sqrt a,\notag\\
 \Tr(WMM^\dagger)&=[2(1-t)+z]/\sqrt a=3/\sqrt a,\notag\\
 \Tr(WNN^\dagger)&=t(1+z)/\sqrt a=3/\sqrt a.
\end{align}
Taking the weighted trace of the expression for $H$ proves $p+q_1+q_2=a(3+1/z)/3=1$ exactly.

\emph{Global certificate.} Let $K_0,K_1\in\C^{3\times r}$ be arbitrary for any finite $r\ge1$, with
\begin{equation}
 S-2\nu\Re u=1-\nu^2,\qquad u=\Tr(K_0^\dagger K_1).
\end{equation}
For $\nu<1$ this is exactly the inherited Frobenius-dual constraint: the arrays
\begin{equation}
 J_\pm=\frac{K_0\pm K_1}{2\sqrt{(1\pm\nu)/2}}
\end{equation}
have combined squared Frobenius norm one, and the transformation is invertible. No reality, rank, diagonal-density or fixed-column-count restriction is imposed.
For row zero the active vector is $(K_0)_{0,:}$; for rows one and two it is $(K_1)_{j,:}$. Call the other vector in each row inactive, and let $s_{\rm act}$ be the total active squared norm. Completing squares gives
\begin{equation}\label{eq:active-square}
 1-\nu^2=(1-\nu^2)s_{\rm act}
       +\sum_{j=0}^2\norm{\text{inactive}_j-\nu\text{active}_j}_2^2.
\end{equation}
Reversing the inner-product orientation in rows one and two does not change its real part. Thus $s_{\rm act}\le1$.
Write the active rows as $k_0,k_1,k_2$. The actual coefficient blocks are
\begin{equation}
 C_\alpha=[\overline{k_{0\alpha}}T\;\;
       \overline{k_{1\alpha}}M+\overline{k_{2\alpha}}N].
\end{equation}
Orthogonal input sectors remove cross products with $T$. The remaining cross products need not vanish as matrices, but $MN^\dagger$ and $NM^\dagger$ have zero diagonal, so their weighted traces vanish. Therefore
\begin{equation}\label{eq:weighted-active}
 \Tr(WCC^\dagger)=\frac3{\sqrt a}s_{\rm act}\le\frac3{\sqrt a}.
\end{equation}
For any positive semidefinite $H_0$, Hilbert--Schmidt Cauchy--Schwarz applied to $W^{1/2}H_0^{1/2}$ and $W^{-1/2}$ yields
\begin{equation}\label{eq:weighted-cauchy}
 (\Tr\sqrt{H_0})^2\le\Tr(WH_0)\Tr(W^{-1}).
\end{equation}
Cyclicity supplies the indicated factors; commutativity and invertibility of $H_0$ are not needed. Since $\Tr(W^{-1})=\sqrt a(3+1/z)$, applying this to $CC^\dagger$ proves
\begin{equation}\label{eq:max-global}
 \norm C_1^2\le3(3+1/z)=9+3/z.
\end{equation}

\emph{Attainment and all equality cases.} Use three columns, with only
\begin{align}
 (K_0)_{00}&=\sqrt p,&(K_1)_{00}&=\nu\sqrt p,\notag\\
 (K_1)_{11}&=\sqrt{q_1},&(K_0)_{11}&=\nu\sqrt{q_1},\notag\\
 (K_1)_{22}&=\sqrt{q_2},&(K_0)_{22}&=\nu\sqrt{q_2}
\end{align}
nonzero. They have $S=1+\nu^2$, $u=\nu$. Their blocks are $C_0=\sqrt p[T\;0]$, $C_1=\sqrt{q_1}[0\;M]$, $C_2=\sqrt{q_2}[0\;N]$, independently of $\nu$. Thus $CC^\dagger=H$ and
$\norm C_1^2=a(3+1/z)^2=9+3/z$, attaining the global bound.
For any maximizer, equality in~\eqref{eq:weighted-active} forces $s_{\rm act}=1$. Equality in~\eqref{eq:weighted-cauchy} forces
$W^{1/2}H_0^{1/2}=cW^{-1/2}$ with $c>0$, hence $H_0=c^2W^{-2}$. The equality of weighted traces and $a(3+1/z)=3$ force $c^2=1$. Finally~\eqref{eq:active-square} forces every inactive row to equal $\nu$ times its active row, giving $S=1+\nu^2$. Individual arrays need not be unique, but~\eqref{eq:maximizer-gram} holds for every optimizer. The lower-two squared singular-value sum is $8a/7=R_*$, greater than $S$ precisely when $\nu^2<R_*-1$. Since $\sqrt7<3$, this interval is nonempty; its endpoint gives equality, not violation. A favorable choice among maximizers therefore cannot rescue the tail inequality.

\emph{Complete encoder and payoff.} Define $A_\alpha=C_\alpha^\dagger H^{-1/2}$ for the displayed three blocks. These $6\times4$ matrices satisfy $\sum_\alpha A_\alpha^\dagger A_\alpha=I_4$, so they are a complete deterministic encoder on the entire logical space. With $(w_0,w_1,w_2)=(p,q_1,q_2)$, sector support and the zero weighted cross traces give
\begin{equation}
 \Tr(B_\beta A_\alpha)=\delta_{\alpha\beta}\frac{3\sqrt{w_\alpha}}{\sqrt a}.
\end{equation}
The actual composed Kraus operators, together with $\R\N_\nu=\R$, therefore give the normalized Bell fidelity
\begin{equation}
 16F=\sum_{\alpha,\beta}|\Tr(B_\beta A_\alpha)|^2=9/a=9+3/z.
\end{equation}
All outcomes count; auxiliary indices are not communicated labels. Conversely the inherited Frobenius-dual identity and vertical encoder isometry imply $4\sqrt F\le\max_K\norm C_1$ for every encoder. Finite-dimensional channels admit finite Kraus representations, so~\eqref{eq:max-global} bounds all CPTP encoders for $\nu<1$. The channel identity extends the same physical optimum to $\nu=1$, without using the degenerate auxiliary transformation there.
Finally the balanced benchmark obeys $G_{4,3}(\nu)\ge(6+4\sqrt2)/16$ by choosing angle zero. Since $3+3/\sqrt7<9/2<4\sqrt2$, this strictly exceeds~\eqref{eq:fixed-decoder-optimum} for every $\nu\ge0$.
\end{proof}
This closes the maximizer-restricted tail route, not the unrestricted $D=4,d=3$ transmission problem. The general higher-dimensional replacement converse and imperfect-calibration minimax remain open. The written analytical proof is retained unchanged. The finite complex-matrix content of Theorem~\ref{thm:maximizer-tail} is additionally verified by the Lean endpoints described below; no numerical optimizer or SDP computation is used.

\section{Operational scope and conclusion}\label{sec:scope}
A fixed balanced encoding suffices throughout this channel family; the optimal recovery changes with the surviving pointer coherence. The mixed-Kraus spectral proof establishes the joint CPTP optimum~\eqref{eq:G}, and the simultaneous dual witness explains why the primal construction meets every bound. The classical results resolve a different resource constraint: two labels fall short of the qubit ceiling, and a budget on additional-label probability quantifies how that gap closes.

An apparatus application requires independent justification of the complete cut in Section~\ref{sec:model}, including the seed-conditional channel, source, and readout. A diagonal pointer marginal is insufficient: on the ideal maximally mixed input, the balanced encoding has one even at perfect coherent transmission. A third classical label changes the resource in a different way. These results certify neither physical calibration nor a joint coherence--tail-budget frontier.

The four-dimensional spectral obstruction in Section~\ref{sec:d4} is exact. No higher-dimensional unrestricted transmission theorem is proved, and the imperfect-calibration minimax problem remains separate and unresolved.

\paragraph{Formal verification and reproducibility.}
The accepted companion contains 446 cumulative Lean compile modules. Its source-bound ledger classifies 94 selected mathematical assertion bundles as exact: 87 classifications are inherited from the independently reviewed 433-module ledger, and seven were independently reviewed against the 446-module source. Nine model-convention units, seven scope units and four external-attribution units are separately inventoried and excluded. Thus 94/94 refers only to that fixed selected-bundle denominator, not every sentence, scientific interpretation, novelty claim, or external result. The ledger retains the precise theorem bindings and qualifications in \path{accepted_source/coverage/}. For delivered endpoints and hash-checked historical path resolution, see \path{EVIDENCE_NAVIGATOR.md} and \path{EVIDENCE_PATHS.json}.

The current endpoint layer includes actual bundled CPTP encoder and recovery domains for the sharp boundary, the fixed-decoder optimum, and the perfect-pass minimax problems. The fixed-decoder result is not an unrestricted higher-dimensional joint optimum. Perfect-calibration rigidity concerns exact calibration, not approximate calibration. The ordinary no-erasure score is distinct from the erasure-minimax score. The local small-coherence analytic continuation does not assert a negative-coherence physical optimizer. These qualifications are retained alongside the mathematical statements above and the detailed source-bound ledger.

The accepted proof checkpoint and its build, axiom, control and independent-review evidence are retained without modification in \path{accepted_source/lean_checkpoint/}. The last accepted increment added 13 modules to 433 inherited modules: ten mathematical modules, two controls and one audit. The accepted evidence records 160 mathematical negative tests and 144 inherited warning markers, with no new warning markers or kernel errors. Module and declaration counts describe implementation, not numbers of manuscript claims. No fresh post-reset cold replay is claimed here.

The independent source, evidence and manuscript reviews recorded with that checkpoint are ordinary reviews, not Ultra or external human peer review. The complete historical verification narrative is preserved verbatim in \path{historical_verification.tex}; historical checkpoint reconstruction follows \path{accepted_source/REASSEMBLY.md}. Those historical limitations describe earlier proof layers and must not be read as the current coverage verdict. This editorial consolidation changes no scientific statement or appendix. Fresh full-manuscript A/B critique and refinement have been completed; reports and provenance are supplied with the current companion.

\paragraph{Lean coverage update.} A subsequent local Lean check verifies the exact unrestricted joint CPTP fidelity in Eq.~\eqref{eq:G} of Theorem~\ref{thm:main}. It proves both attainment and the upper bound over all encoders and recoveries for every permitted pointer coherence. The angle characterization and the separate fixed-decoder, minimax and higher-dimensional statements are outside this selected check. These checks were performed locally. No hosted verification is claimed for this coverage update.

\appendix
\section{Proof of the perfect-pass minimax values}\label{app:minimax}
Keep $a=(1+\nu)/2$, $b=(1-\nu)/2$. Use the balanced $W$ in~\eqref{eq:W}; its complement is spanned by $z=(e_2-e_3)/\sqrt2$. Define the complete erasure reader by Kraus operators $K_0=\iota W^\dagger$ and $K_1=\ket e\bra z$, where $e$ is the erasure output. Its successful part is just $W^\dagger$. Since
\[
M=W^\dagger ZW=\diag(1,0,-1),
\]
the encoding $W$ produces successful Kraus $\sqrt a I_3$, $\sqrt bM$. Therefore
\begin{equation}\label{eq:minattain}
F=a,\qquad s=a+2b/3,\qquad q=a+b/6=(7+5\nu)/12.
\end{equation}
It remains to prove an upper bound against every encoder for this reader, then a lower bound for every admissible reader.

\subsection{Upper bounds for the erasure reader}
Use row-major vectorization $\ket{A}\!\rangle=\sum_{h,i}A_{hi}\ket h\ket i$. An arbitrary encoder has unnormalized Choi matrix $\Gamma=\sum_\alpha\ket{A_\alpha}\!\rangle\langle\!\bra{A_\alpha}$, with $\Gamma\succeq0$, $\Tr_H\Gamma=I_3$, $\Tr\Gamma=3$. Put $w_g=\vecop(P_gW)$. These orthogonal vectors have squared norm $3/2$. The Bell cost is
\begin{equation}\label{eq:Cmini}
C=\ket{w_0}\bra{w_0}+\ket{w_1}\bra{w_1}
+\nu(\ket{w_0}\bra{w_1}+\ket{w_1}\bra{w_0}).
\end{equation}
Its only possibly nonzero eigenvalues are $3a$ and $3b$. Thus $F=\Tr C\Gamma/9\le a$ for every encoder.

For the score let $T=\N_\nu(WW^\dagger)$ and $O=C+T\otimes I_3$. Then $q=\Tr O\Gamma/12$. We claim
\begin{equation}\label{eq:scoredual}
I_4\otimes Y-O\succeq0,\qquad
Y=\diag(3a+1,4a,3a+1).
\end{equation}
Here $T$ equals one on physical coordinates $e_1,e_4$ and is $\tfrac12\left(\begin{smallmatrix}1&\nu\\\nu&1\end{smallmatrix}\right)$ on $(e_2,e_3)$.

To verify~\eqref{eq:scoredual}, take the matched-coordinate subspace spanned by $(e_1,1),(e_4,3),(e_2,2),(e_3,2)$, using the physical--logical tensor labels. Reflection exchanges the first two vectors and the last two vectors. In the normalized even and odd bases, put $v=(\sqrt2,1)^{\mathrm T}$, with $\norm v^2=3$. The two slack blocks are
\begin{equation}\label{eq:minblocks}
\begin{aligned}
S_+&=3aI_2-avv^{\mathrm T},\\
S_-&=3aI_2+\diag(0,\nu)-bvv^{\mathrm T}\\
&=3\nu I_2+b(3I_2-vv^{\mathrm T})+\diag(0,\nu).
\end{aligned}
\end{equation}
Both are positive semidefinite. Outside that invariant subspace $C=0$; moreover $T\le I_4$ and $Y\ge4aI_3\ge2I_3$, so the slack is positive there too. Taking the trace against $\Gamma$ gives
\[
q\le\Tr Y/12=(10a+2)/12=(7+5\nu)/12.
\]
This proves both all-encoder upper bounds, with attainment~\eqref{eq:minattain}. The score bound was not inferred by substituting the balanced success probability into a Bell-only inequality.

\subsection{Lower bounds for every perfect-pass reader}
For any $\R\in\mathfrak R_0$ choose a perfectly passing $\E_0$. The identity branch of~\eqref{eq:noise} already gives $F(\R\N_\nu\E_0)\ge a$, since the other branch contributes nonnegatively. This proves the Bell minimax lower bound.

For the score, first show $\E_0(\rho)=V\rho V^\dagger$ for some isometry $V:\C^3\to\C^4$. Map erasure to an arbitrary qutrit state to obtain a CPTP left inverse. If $A_i$ and $B_j$ are Kraus operators for the encoder and left inverse, the identity channel has Choi rank one, so $B_jA_i=\alpha_{ji}I_3$. Completeness implies
\[
A_i^\dagger A_{i'}=\beta_{ii'}I_3,\qquad
\beta_{ii'}=\sum_j\overline{\alpha_{ji}}\alpha_{ji'}.
\]
Unitary diagonalization of the positive matrix $\beta$ produces Kraus operators with mutually orthogonal isometric ranges. Each nonzero range has dimension three. Two such ranges cannot fit in dimension four, so there is only one, giving $V$.

Dephase the reader output between logical and erasure sectors; this changes neither perfect pass nor score. Rotate its successful Kraus operators so $K_0V=I_3$ and $K_jV=0$ for $j>0$. All loss Kraus annihilate $V$. Write $Q=I_4-VV^\dagger$. The off-diagonal completeness block gives
\[
0=V^\dagger\Bigl(\sum_jK_j^\dagger K_j+\sum_rL_r^\dagger L_r\Bigr)Q=K_0Q.
\]
Consequently $K_0=V^\dagger$ on all of $H$. Every additional Kraus contributes nonnegative score.

Let $X=V^\dagger P_0V$ and $M=V^\dagger ZV=2X-I_3$. Both $X$ and $I-X$ have rank at most two. Thus $M$ has an eigenvalue $+1$, an eigenvalue $-1$, and a remaining $m\in[-1,1]$. It follows that
\[
\Tr M^2+|\Tr M|^2=2+2m^2\ge2.
\]
The mandatory inverse Kraus alone therefore contributes at least $2/12=1/6$ to the score in the $Z$ branch. The identity branch passes with score one. Using $V$ as an allowed noisy encoder gives $q\ge a+b/6$. The supremum over encoders can only be larger. Together with~\eqref{eq:scoredual}, this proves Proposition~\ref{prop:minimax}.

\section{Checks on the spectral proof}\label{app:checks}
The two-sector tail inequality must retain its Kraus-completeness hypothesis. Sector operator- and nuclear-norm constraints alone are insufficient. For example, the relaxed diagonal matrices
\[
C_0=\diag(1,1/2,1/2),\quad
C_1=\diag(1/5,\sqrt{79}/10,\sqrt{79}/10)
\]
each have operator norm at most one and nuclear norm at most two, but $C_0C_0^\dagger+C_1C_1^\dagger=(26/25)I_3$, whose lower-two-eigenvalue sum exceeds two. No valid complete-Kraus realization of those relaxed matrices is asserted.

Nor can~\eqref{eq:singtail} be replaced by $s_2+s_3\le\sqrt p+\sqrt q$. In a single sector take
\[
D_0=\sqrt{\frac23}\begin{pmatrix}1&0\\0&1/\sqrt2\\0&0\end{pmatrix},\qquad
D_1=\sqrt{\frac23}\begin{pmatrix}0&0\\1/\sqrt2&0\\0&1\end{pmatrix}.
\]
These obey $D_0^\dagger D_0+D_1^\dagger D_1=I_2$. Equal coefficient weights give $X=I_3/3$, so for $p=1,q=0$ the lower-two square-root sum is $2/\sqrt3>1$. The proved squared-tail bound remains valid.

These controls explain why Lemmas~\ref{lem:one} and~\ref{lem:two} are needed. The scalar identity~\eqref{eq:square}, Kraus completeness, payoff, endpoints and quadratic expansion can be checked with exact algebra, but those finite checks alone do not prove the universal CPTP quantifiers.

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}